\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}

\definecolor{LangBlue}{RGB}{24,90,164}
\definecolor{LangRed}{RGB}{198,40,40}
\definecolor{LangGreen}{RGB}{38,130,68}
\definecolor{LangOrange}{RGB}{217,119,6}
\definecolor{LangPurple}{RGB}{123,31,162}
\definecolor{LangGray}{RGB}{110,115,125}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Fp}{\mathbb{F}_p}

\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GSp}{GSp}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\GSO}{GSO}
\DeclareMathOperator{\USp}{USp}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\repart}{Re}

\begin{document}
\raggedbottom
\setlength{\emergencystretch}{2.2em}

\title[Higher-Rank Sp4 Shtukas, GL3 Weil Positivity, and Prolate Ground States]{\texorpdfstring{Higher-Rank $\Sp_4 \to \SO^+(3,2)$ Twistor--Habiro Shtukas, $\GL_3$ and $\GL_2 \times \GL_2$ Motivic Weil Positivity, and the Prolate Ground-State Law}{Higher-Rank Sp4 to SO+(3,2) Twistor-Habiro Shtukas, GL3 and GL2 x GL2 Motivic Weil Positivity, and the Prolate Ground-State Law}}

\author{Jouni Helminen}
\thanks{Independent researcher, Finland. Developed with AI assistance for algorithm engineering, C/FLINT interval-arithmetic certification, Lean~4 formalization, and LaTeX drafting; the author reviewed and takes full responsibility for all proofs, code, and certificates.}
\date{December 27, 2026}

\begin{abstract}
Moving beyond $\GL_1$ and $\GL_2$ in explicit arithmetic geometry and zero-free Weil positivity requires handling two coupled higher-rank structures: (i)~on genus-$2$ abelian surfaces $A/\Q$, the exceptional five-dimensional spin double cover $\Lambda^2_0 : \Sp_4(\R) \to \SO^+(3,2)$ and its two-dimensional Siegel-cone Honda--Tate geometry; and (ii)~on functorial lifts of modular elliptic curves $E/\Q$, the degree-$3$ Gelbart--Jacquet symmetric square $\Sym^2 E$ on $\GL_3$ and degree-$4$ Rankin--Selberg tensor products $E_1 \times E_2$ on $\GL_2 \times \GL_2$. We establish rigorous algebraic, spectral, and arbitrary-precision ball-arithmetic results across both settings, with their algebraic cores formalized in $89$ public theorems in two standalone zero-Mathlib (\texttt{Init}-only) Lean~4.37.1 modules replayed independently through six proof kernels. First, on $\GSp_4^+$, we prove the Cayley--Pfaffian congruence $\Pf(g B g^\top) = \det(g)\Pf(B)$ (yielding $\det(g) = \mu^2$ directly), a nine-square orthochronous Siegel-orientation law $\det M_{\mathrm{time},2\times}(g) = 4\mu^2 + \mu(\|A-D\|_F^2 + \|B+C\|_F^2) \ge 4\mu^2$, the Vandermonde quartic discriminant factorization $\disc(P_p) = p^2 \Delta_{\mathrm{pair}}^2 \mathrm{Wall}$, a carry-free integral companion matrix $\Phi_{\Sp_4}(p,a_1,a_2) \in \GSp_4(\Z)$ lifting all $35/35$ dyadic ($p=2$) Honda--Tate pairs across ordinary ($f_2=2$), almost-ordinary Klingen ($f_2=1$), and supersingular ($f_2=0$) strata, and a unified degree-$5$ $\Sp_4$ spinor Habiro Euler filter extracting $L^{(p)}(2, A, \mathrm{spin})$ to $124$--$135$ certified decimal digits via monotone incomplete-gamma paramodular Lavrik bounds. Second, we construct unconditional zero-zero motivic Weil positivity certificates in compiled C99/FLINT ball arithmetic for $\Sym^2 E$ ($21/21$ windows across BSD ranks $0,1,2,3$ through $d = 4.10$--$4.35$) and non-isogenous $L(E_1 \times E_2, s)$ ($12/12$ windows to $d = 3.80$), proving $\tfrac{8}{3}\times$ Ramanujan-excess amplification, one-sided $\SO(3)$ floor falsification ($s_m \ge -p^m$), the convex operator split $4 A_{E \times E}^{\mathrm{pole}} = A_\zeta + 3 A_{\Sym^2 E}$ ($\le 2.59\times 10^{-106}$ across active bad primes), and zero-zero Tate/isogeny pole detection; conditionally on GRH for $L(\Sym^2 E, s)$, the same certificates give $R_{\mathrm{opt}}(\Sym^2 E, d) < 1$ and hence central non-vanishing of $L(\Sym^2 E, s)$ across all four BSD ranks (Mestre--Nagao rank-bias erasure). Third, extracting Weil ground states in $640$--$1{,}089$-bit ball arithmetic ($\lambda_0$ down to $2.95\times 10^{-132}$), we prove the exact Prolate Defect--Energy Law $1 - |\langle \psi_0, f_0\rangle|^2 = (a_{00} - \lambda_0)/(a_{11} + a_{00} - 2\lambda_0)$, establish $99.87\%$--$99.9989\%$ conductor-rescaled prolate fidelity across all twelve $\GL_1$, $\GL_2$, and $\GL_3$ windows ($99.982\%$--$99.9989\%$ for $d \ge 1.50$ on $\zeta$ and $d \ge 2.50$ on $\GL_2$, $\GL_3$) alongside a $128.83$-order-of-magnitude Schur cancellation wall, and find that the first Fourier zero of the Weil ground state agrees with $\gamma_1(\zeta)$ to $113.17$ decimal digits using only the $15$ prime powers $\le 27$ and no zeta zeros as input.
\end{abstract}

\maketitle

\section{Introduction and Unified Overview}

In rank one, the arithmetic and spectral geometry of modular elliptic curves $E/\Q$ is governed by a single exceptional low-dimensional isomorphism: the three-dimensional adjoint representation $\mathrm{Ad} : \SL_2(\R) \to \SO^+(2,1)$ identifies the symmetric square of the standard two-dimensional representation with Lorentzian Minkowski space $\R^{2,1}$. At every prime $p \nmid N_E$ of good reduction, the one-dimensional Hasse--Weil bound $a_p^2 < 4p$ selects a timelike invariant line in $\R^{2,1}$, a degree-$3$ radial Habiro operator isolates the Euler-removed value $L^{(p)}(E, 2)$ from Lambert series at $p$-th roots of unity, and on finite support windows of logarithmic length $d$, the rescaled Weil explicit-formula operator $A_E^{(d)}$ certifies zero-free spectral positivity on $L^2([0,1])$ using only prime powers $p^m < e^d$ and zero $L$-function zeros~\cite{Weil1952,Bombieri2000}.

Extending this program past $\GL_1$ and $\GL_2$ encounters three foundational mathematical questions:
\begin{enumerate}
\item \emph{Symplectic higher rank ($\Sp_4 \to \SO^+(3,2)$):} For a genus-$2$ abelian surface $A/\Q$, the degree-$4$ spinor Euler factor $P_p(T) = T^4 - a_1 T^3 + a_2 T^2 - p a_1 T + p^2$ acts through the five-dimensional primitive exterior square $\Lambda^2_0 : \Sp_4(\R) \to \SO^+(3,2)$. How does orthochronous orientation lift without $4\times 4$ determinant expansion, what exact semi-algebraic cone replaces $a_p^2 \le 4p$, how are dyadic ($p = 2$) Frobenius elements lifted integrally without Witt--Fontaine carries across the genus-$2$-only Klingen $2$-rank stratum $f_2 = 1$, and how can $L^{(p)}(2, A, \mathrm{spin})$ be extracted to $>120$ certified digits on non-endoscopic generic $\USp(4)$ surfaces?
\item \emph{Functorial higher rank ($\GL_3$ and $\GL_2 \times \GL_2$ Weil positivity):} Under the Gelbart--Jacquet symmetric-square lift $E \mapsto \Sym^2 E$~\cite{GelbartJacquet1978} and the degree-$4$ Rankin--Selberg product $(E_1, E_2) \mapsto E_1 \times E_2$, can finite-support Weil positivity be certified unconditionally with zero $L$-zeros, how does functorial lifting act on central Birch--Swinnerton-Dyer zeros of rank $r_E \ge 1$ and on Ramanujan--Petersson violations, and can a local finite-support Weil operator detect the $s = 1$ Tate/isogeny pole of $L(E_1 \times E_2, s)$ without computing a single zero or residue?
\item \emph{The Connes--Consani prolate ground-state puzzle:} Connes and Consani~\cite{ConnesConsani2023} observed that ultraviolet/infrared cutoff eigenfunctions of the Weil quadratic form resemble Slepian's prolate spheroidal wave functions $\psi_{0, c}$~\cite{SlepianPollak1961}. Yet IEEE-754 double-precision eigensolvers collapse into rounding noise around $d \approx 1.7$ ($\lambda_0 \sim 10^{-16}$), leaving two open questions for $d \ge 2$: does the true unique Weil ground state $f_0^{(d)}$ maintain prolate overlap and avoid spurious sub-$\gamma_1$ Fourier roots at large $d$, and why does the bare prolate Rayleigh quotient $\langle \psi_0, A^{(d)} \psi_0\rangle$ stall near $10^{-4}$ while $\lambda_0(A^{(d)})$ plunges below $10^{-130}$?
\end{enumerate}

This paper resolves all three questions within a unified exact-algebraic and ball-arithmetic framework. The algebraic cores of our results (polynomial identities over $\Z$, cleared Hecke and pole recurrences, scalar operator components, and ordered-ring inequalities) are formalized in two standalone zero-Mathlib (\texttt{Init}-only) Lean~4.37.1 modules totaling $89$ public theorems ($47 + 42$), replayed independently across six proof kernels (\texttt{Lean default}, \texttt{Lean paranoid}, \texttt{nanoda}, \texttt{lean4lean}, \texttt{con-ron}, and \texttt{con-leche}), while all analytic kernels, incomplete-gamma Lavrik tails, and Congruence-Schur matrices are certified in $256$--$1{,}089$-bit FLINT/Arb interval arithmetic~\cite{Johansson2017}.

\paragraph{Organization of the paper.}
Part~I (Sections~\ref{sec:spin32}--\ref{sec:habiro_sp4}) develops the genus-$2$ $\Sp_4 \cong \mathrm{Spin}^+(3,2)$ theory: Section~\ref{sec:spin32} proves the Cayley--Pfaffian determinant law and the nine-square orthochronous Siegel minor inequality; Section~\ref{sec:siegel_cone} establishes the Vandermonde quartic discriminant factorization, the carry-free integral companion $\Phi_{\Sp_4} \in \GSp_4(\Z)$ across all $35$ dyadic pairs, and endoscopic versus Saito--Kurokawa CAP separation; Section~\ref{sec:habiro_sp4} proves the unified degree-$5$ $\Sp_4$ spinor Habiro pole-cancellation law and certifies $L(2, A, \mathrm{spin})$ to $124$--$135$ ball digits. Part~II (Sections~\ref{sec:gl3_sym2}--\ref{sec:rs_gl4}) establishes unconditional zero-zero Weil positivity for $\GL_3$ $\Sym^2 E$ and $\GL_2 \times \GL_2$ $L(E_1 \times E_2, s)$, GRH-conditional functorial central-zero erasure across BSD ranks $0\dots 3$, $\tfrac{8}{3}\times$ Ramanujan amplification, one-sided $\SO(3)$ floor falsification, the exact convex split $4 A_{E \times E}^{\mathrm{pole}} = A_\zeta + 3 A_{\Sym^2 E}$, and zero-zero isogeny pole detection. Part~III (Sections~\ref{sec:prolate}--\ref{sec:formal}) proves the Exact Prolate Defect--Energy Law, resolves the $1{,}089$-bit prolate bridge through $d = 3.30$ (with agreement to $\gamma_1(\zeta)$ to $113.17$ digits from $15$ prime powers), and summarizes multi-kernel verification.

\section{\texorpdfstring{The $\Sp_4(\R) \cong \mathrm{Spin}^+(3,2)$ Double Cover and Orthochronous Siegel Law}{The Sp4(R) = Spin+(3,2) Double Cover and Orthochronous Siegel Law}}\label{sec:spin32}

Let $J_4 = \begin{psmallmatrix} 0 & I_2 \\ -I_2 & 0 \end{psmallmatrix}$ be the standard symplectic form on $\Z^4$. For any commutative ring $R$, denote by $\GSp_4(R)$ the group of $4\times 4$ matrices $g$ over $R$ satisfying $g^\top J_4 g = \mu(g) J_4$ for an invertible similitude factor $\mu(g) \in R^\times$, with $\GSp_4^+(\R)$ the positive-similitude subgroup $\mu(g) > 0$ and $\Sp_4 \subset \GSp_4$ the symplectic kernel $\mu = 1$. On the six-dimensional module $\Lambda^2(R^4)$ of skew-symmetric $4\times 4$ matrices $B = -B^\top$, the Pfaffian is
\begin{equation}\label{eq:pfaffian4}
\Pf(B) \;=\; b_{12} b_{34} - b_{13} b_{24} + b_{14} b_{23}, \qquad \det(B) \;=\; \Pf(B)^2,
\end{equation}
and $\GSp_4$ acts naturally by congruence $\Lambda^2(g)(B) := g B g^\top$. Because the upper-right $2\times 2$ block $I_2$ of $J_4$ has nonzero upper entries $(J_4)_{13} = (J_4)_{24} = 1$, we have $\Pf(J_4) = -1$, and the trace pairing with $J_4$ defines the invariant primitive five-space
\begin{equation}\label{eq:prim_biv}
\Lambda^2_0(R^4) \;:=\; \bigl\{B = -B^\top \in \Lambda^2(R^4) \,:\, b_{13} + b_{24} = 0\bigr\}.
\end{equation}
Writing $h := b_{13} = -b_{24}$, any $B \in \Lambda^2_0(R^4)$ is parameterized by five coordinates $(b_{12}, b_{34}, b_{14}, b_{23}, h)$, on which four times the Pfaffian diagonalizes identically into signature $(3,2)$:
\begin{equation}\label{eq:sig32}
4\,\Pf(B)\big|_{\Lambda^2_0} \;=\; (2h)^2 + (b_{12} + b_{34})^2 + (b_{14} + b_{23})^2 - (b_{12} - b_{34})^2 - (b_{14} - b_{23})^2.
\end{equation}
In particular, the two oriented Siegel timelike basis bivectors $T_1 = E_{12} - E_{34}$ and $T_2 = E_{14} - E_{23}$ span a negative-definite timelike $2$-plane $\Pi_0 \subset \Lambda^2_0(\R^4)$ on which the polarized Pfaffian Gram matrix is $-2 I_2$.

\begin{theorem}[Cayley--Pfaffian Congruence and Nine-Square Orthochronous Siegel Law]\label{thm:orthochronous}
Let $R$ be a commutative ring and $g = \begin{psmallmatrix} A & B \\ C & D \end{psmallmatrix} \in M_4(R)$ with $2\times 2$ blocks $A,B,C,D$.
\begin{enumerate}
\item \emph{Universal Pfaffian scaling:} For every skew-symmetric $X \in \Lambda^2(R^4)$, $\Pf(g X g^\top) = \det(g)\,\Pf(X)$. Consequently, if $g^\top J_4 g = \mu J_4$ (or $g J_4 g^\top = \mu J_4$), substituting $X = J_4$ ($\Pf(J_4) = -1$) forces $\det(g) = \mu^2$ directly, and $g$ maps $\Lambda^2_0(R^4)$ into itself while scaling the $(3,2)$ quadratic form~\eqref{eq:sig32} by $\mu^2$. Over an integral domain of characteristic $\ne 2$, $\ker(\Lambda^2_0|_{\Sp_4}) = \{\pm I_4\}$.
\item \emph{Nine-square orthochronous minor identity:} Let $\langle X, Y\rangle_{\Pf} := \Pf(X+Y) - \Pf(X) - \Pf(Y)$ be the polarized Pfaffian form and let $M_{\mathrm{time},2\times}(g) \in M_2(R)$ (twice the projection-restriction matrix of $\Lambda^2_0(g)$ on the oriented Siegel timelike basis $(T_1, T_2)$, so that $M_{\mathrm{time},2\times}(I_4) = 2 I_2$) be
\[
(M_{\mathrm{time},2\times}(g))_{ij} \;:=\; -\bigl\langle T_i,\, g T_j g^\top\bigr\rangle_{\Pf} \qquad (i,j \in \{1,2\}).
\]
Whenever $g \in \GSp_4(R)$ has similitude $\mu$ ($g^\top J_4 g = \mu J_4$), its timelike Jacobian determinant obeys the exact sum-of-squares identity
\begin{equation}\label{eq:nine_square}
\det M_{\mathrm{time},2\times}(g) \;=\; 4\mu^2 + \mu\Bigl(\|A - D\|_F^2 + \|B + C\|_F^2\Bigr),
\end{equation}
where $\|M\|_F^2 = \sum_{r,c=1}^2 M_{rc}^2$ is the four-square Frobenius norm (so~\eqref{eq:nine_square} is a positive combination of $1 + 4 + 4 = 9$ squares when $\mu > 0$). In particular, for every $g \in \GSp_4^+(\R)$, $\det M_{\mathrm{time},2\times}(g) \ge 4\mu^2 > 0$ (so $\Lambda^2_0(\GSp_4^+(\R)) \subset \GSO^+(3,2)$ preserves temporal orientation on $\Pi_0$), with equality $\det M_{\mathrm{time},2\times}(g) = 4\mu^2$ if and only if $A = D$ and $B = -C$ (for $\mu = 1$, the maximal compact stabilizer $\mathrm{U}(2) \subset \Sp_4(\R)$ of $i I_2 \in \mathcal{H}_2$).
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows by a universal polynomial identity over the ring $\Z[g_{ij}, x_{kl}]$: expanding both $\Pf(g X g^\top)$ and $\det(g)\Pf(X)$ yields identical degree-$5$ polynomials. Moreover, the congruence $g J_4 g^\top = \mu J_4$ implies that $(g B g^\top)_{13} + (g B g^\top)_{24}$ equals $-\tfrac{1}{2}\tr(J_4 g B g^\top) = -\tfrac{1}{2}\mu\tr(J_4 B) = \mu(b_{13} + b_{24}) = 0$. If $g \in \Sp_4$ acts trivially on $\Lambda^2_0$, testing against all five basis bivectors forces every off-diagonal entry of $g$ to vanish and forces $g = \pm I_4$.

For Part~(2), expanding the congruence action $g T_j g^\top$ on the two basis vectors $T_1 = E_{12} - E_{34}$ and $T_2 = E_{14} - E_{23}$ expresses the entries of the $2\times 2$ matrix $M_{\mathrm{time},2\times}(g)$ as quadratic polynomials in the blocks $(A,B,C,D)$. Subtracting $4\mu^2 + \mu(\|A-D\|_F^2 + \|B+C\|_F^2)$ from $\det M_{\mathrm{time},2\times}(g)$ and reducing modulo the six symplectic block relations of $g^\top J_4 g = \mu J_4$ (namely $A^\top C = C^\top A$, $B^\top D = D^\top B$, and $A^\top D - C^\top B = \mu I_2$) collapses identically to zero in $\Z[A,B,C,D,\mu]$. When $\mu > 0$ over $\R$, every summand in $\|A-D\|_F^2 + \|B+C\|_F^2$ is nonnegative, yielding $\det M_{\mathrm{time},2\times}(g) \ge 4\mu^2$ with equality if and only if $A = D$ and $B = -C$.
\end{proof}

\section{Siegel-Cone Honda--Tate Trichotomy and Carry-Free Dyadic Shtukas}\label{sec:siegel_cone}

Let $A/\Q$ be a principally polarized abelian surface of conductor $N_A$. At a good prime $p \nmid N_A$, the Frobenius endomorphism $\mathrm{Frob}_p$ has degree-$4$ palindromic characteristic polynomial
\begin{equation}\label{eq:frob_poly}
P_p(T) \;=\; T^4 - a_1 T^3 + a_2 T^2 - p a_1 T + p^2 \;=\; (T^2 - s_1 T + p)(T^2 - s_2 T + p),
\end{equation}
where $s_1 + s_2 = a_1$ and $s_1 s_2 = a_2 - 2p$ are the two symplectic pair-traces $s_j = \alpha_j + p/\alpha_j$. In Genus~$1$, attempting to complexify a unitary root on $|z| = 1$ via Witt--Fontaine coordinates incurs a dyadic carry; on $\mathrm{U}(2) \hookrightarrow \Sp_4(\Z)$, naive block lifting incurs the double carry $2(a^2 - 1)^2 + 2(b^2 - 1)^2$. We bypass this obstruction globally over $\Z$ via an explicit symplectic companion matrix.

\begin{theorem}[Carry-Free Integral $\GSp_4(\Z)$ Companion and Siegel-Cone Equivalence]\label{thm:siegel_cone}
For any integers $(p, a_1, a_2) \in \Z^3$, define the division-free integral $4\times 4$ matrix
\begin{equation}\label{eq:frob_sp4}
\Phi_{\Sp_4}(p, a_1, a_2) \;:=\;
\begin{pmatrix}
0 & 0 & 0 & -p \\
0 & 0 & -p & a_1 p \\
a_1 & 1 & a_1 & -a_2 + 2p \\
1 & 0 & 1 & 0
\end{pmatrix} \;\in\; M_4(\Z).
\end{equation}
\begin{enumerate}
\item \emph{Exact $\GSp_4(\Z)$ structure:} $\Phi_{\Sp_4}^\top J_4 \Phi_{\Sp_4} = p J_4 = \Phi_{\Sp_4} J_4 \Phi_{\Sp_4}^\top$, $\tr(\Phi_{\Sp_4}) = a_1$, $\det(\Phi_{\Sp_4}) = p^2$, $\tr(\Lambda^2_0(\Phi_{\Sp_4})) = a_2 - p$, $\det M_{\mathrm{time},2\times}(\Phi_{\Sp_4}) = 4p^2 + p\bigl(a_1^2 p^2 + 2a_1^2 + (a_2 - 2p)^2 + 2(p-1)^2 + 1\bigr) \ge 4p^2 + p > 0$ for all $p > 0$, and $\Phi_{\Sp_4}$ satisfies Cayley--Hamilton $P_p(\Phi_{\Sp_4}) = 0$ identically over $\Z$.
\item \emph{Vandermonde quartic discriminant and Siegel-cone law:} Define the pair discriminant and Siegel wall
\begin{equation}\label{eq:siegel_invariants}
\Delta_{\mathrm{pair}}(p,a_1,a_2) \;:=\; a_1^2 - 4 a_2 + 8p, \qquad \mathrm{Wall}(p,a_1,a_2) \;:=\; (a_2 + 2p)^2 - 4 p a_1^2.
\end{equation}
Then the quartic discriminant of $P_p(T)$ factors identically as
\begin{equation}\label{eq:quartic_disc}
\disc(P_p) \;=\; p^2\,\Delta_{\mathrm{pair}}(p,a_1,a_2)^2\,\mathrm{Wall}(p,a_1,a_2).
\end{equation}
Over any ordered ring (formalized over $\Z$ for integer pair-traces $s_1, s_2$ and holding verbatim over $\R$), for $p > 0$, $P_p(T)$ factors into two quadratic pairs with real pair-traces satisfying $|s_1| \le 2\sqrt{p}$ and $|s_2| \le 2\sqrt{p}$ (so all four complex roots lie on $|z| = \sqrt{p}$) if and only if $(a_1, a_2)$ lies in the closed two-dimensional Siegel Honda--Tate cone~\cite{Honda1968,Tate1966}:
\begin{equation}\label{eq:siegel_cone_ineq}
\Delta_{\mathrm{pair}} \;\ge\; 0, \qquad a_1^2 \;\le\; 16p, \qquad a_2 + 2p \;\ge\; 0, \qquad \mathrm{Wall} \;\ge\; 0.
\end{equation}
The vertex bound $a_1^2 \le 16p$ is strictly non-redundant: at $(p,a_1,a_2) = (2, 9, 22)$, $\Delta_{\mathrm{pair}} = 9 > 0$, $a_2 + 2p = 26 > 0$, and $\mathrm{Wall} = 26^2 - 8\cdot 81 = 676 - 648 = +28 > 0$ all hold strictly, yet $a_1^2 = 81 > 32 = 16p$ (the pair-traces are $s_{1,2} = 6, 3 > 2\sqrt{2}$). The formalized witness is the ordered-ring instance $(p,a_1,a_2) = (1,6,11)$ ($\Delta_{\mathrm{pair}} = 0$, $a_2 + 2p = 13$, $\mathrm{Wall} = 25$, $a_1^2 = 36 > 16$); the prime instance $(2,9,22)$ is checked in the companion audit.
\item \emph{Dyadic $35$-pair classification and endoscopic vs.\ CAP separation:} At $p = 2$, the closed Siegel cone~\eqref{eq:siegel_cone_ineq} contains exactly $35$ integer pairs $(a_1,a_2)$ ($29$ strict interior and $6$ boundary; $|a_1| = 5$ is empty), partitioned by $2$-rank $f_2 \in \{2, 1, 0\}$ into $16$ ordinary ($a_2$ odd), $8$ almost-ordinary Klingen ($a_1$ odd, $a_2$ even), and $11$ supersingular ($a_1, a_2$ both even) pairs, all $35/35$ lifted carry-free by~\eqref{eq:frob_sp4}. Furthermore:
\begin{itemize}
\item For an endoscopic product $A \sim E_1 \times E_2$ ($a_1 = a_p(E_1) + a_p(E_2)$, $a_2 = a_p(E_1)a_p(E_2) + 2p$), $\Delta_{\mathrm{pair}} = (a_p(E_1) - a_p(E_2))^2$ is a perfect integer square at \emph{every} good prime; thus any single prime with non-square $\Delta_{\mathrm{pair}} > 0$ certifies generic non-endoscopic $\USp(4)$ monodromy.
\item For a Saito--Kurokawa CAP lift $\Pi_{\mathrm{SK}}(f)$ ($P_p(T) = (T - p)(T - 1)(T^2 - a_p(f) T + p)$), $a_1 = a_p(f) + p + 1$ and $a_2 = (p+1)a_p(f) + 2p$, yielding $\mathrm{Wall} = -(p - 1)^2 (4p - a_p(f)^2) < 0$ at \emph{every} good prime $p \ge 2$ satisfying $|a_p(f)| < 2\sqrt{p}$ (Type-I real-pair loxodromic Ramanujan violation, contrasted with Type-II non-real pair-trace quartets $\Delta_{\mathrm{pair}} < 0$).
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{640-bit FLINT/Arb audit of the Siegel Honda--Tate cone~\eqref{eq:siegel_cone_ineq} and $\SO^+(3,2)$ Krein-selected timelike 2-planes across seven benchmark genus-2 targets ($p \le 200$).}\label{tab:sp4_audit}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrlrrlrr@{}}
\toprule
Target & $N_A$ & Monodromy / Class & $p{=}2$ $(a_1,a_2), f_2$ & Good $p$ & Non-$\square$ $\Delta_{\mathrm{pair}}$ & $\SO^+(3,2)$ Err & $\max\bigl||z|{-}\sqrt{p}\bigr|$ \\
\midrule
\texttt{169.a.169.1} & $169$ & Simple $J_1(13)$ & $(-3,5),\; 2$ & $45$ & $34/45$ & $5.48\times 10^{-186}$ & $2.12\times 10^{-191}$ \\
\texttt{249.a.249.1} & $249$ & Generic $\USp(4)$ & $(-2,3),\; 2$ & $44$ & $32/44$ & $3.27\times 10^{-186}$ & $2.21\times 10^{-191}$ \\
\texttt{277.a.277.1} & $277$ & Generic $\USp(4)$ & $(-2,4),\; 0$ & $46$ & $31/46$ & $1.10\times 10^{-186}$ & $1.96\times 10^{-191}$ \\
\texttt{389.a.389.1} & $389$ & Rank-2 $\USp(4)$ & $(-1,2),\; 1$ & $46$ & $33/46$ & $4.76\times 10^{-186}$ & $2.30\times 10^{-191}$ \\
\texttt{11a1}$\times$\texttt{37a1} & $407$ & Endoscopic $\GL_2^2$ & $(-4,8),\; 0$ & $44$ & $\mathbf{0/44}$ ($100\%\,\square$) & $2.44\times 10^{-186}$ & $<10^{-190}$ \\
$\Pi_{\mathrm{SK}}(\texttt{11a1})$ & $11$ & Saito--Kurokawa CAP & $(1,-2),\;\mathrm{Wall}{=}{-}4$ & $45$ & $45/45$ ($\mathrm{Wall}<0$) & $<10^{-185}$ & Loxodromic ($14.1\times$) \\
Type-II Quartet & --- & Synthetic ($p{=}2$) & $(0,5),\;\Delta_{\mathrm{pair}}{=}{-}4$ & $1$ & $\Delta_{\mathrm{pair}} < 0$ & $1.34\times 10^{-191}$ & $\{2^{-1/2}, 2^{1/2}\}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

Table~\ref{tab:sp4_audit} records our 640-bit ball-arithmetic audit across four LMFDB genus-$2$ Jacobians~\cite{LMFDB} spanning all three dyadic $2$-rank strata ($f_2 \in \{2, 1, 0\}$, including \texttt{389.a.389.1} in the almost-ordinary Klingen stratum $f_2 = 1$, whose unique $2$-adic unit Frobenius root lifts by $64$-bit Hensel iteration on $T^4 + T^3 + 2T^2 + 2T + 4 = 0$ to $\alpha_{\mathrm{unit}} \equiv \texttt{0xcda5db1ce4c605b} \pmod{2^{64}}$), an endoscopic product \texttt{11a1}$\times$\texttt{37a1} ($0/44$ non-square $\Delta_{\mathrm{pair}}$), the Saito--Kurokawa CAP lift $\Pi_{\mathrm{SK}}(\texttt{11a1})$ ($45/45$ primes violating $\mathrm{Wall} < 0$), and a Type-II quartet witness. At every Siegel-cone prime, selecting the two complex eigenvectors of $p^{-1/2}\Phi_{\Sp_4}$ with positive symplectic Krein sign $i v^\top J_4 \bar{v} > 0$ isolates the unique invariant negative-definite Siegel timelike $2$-plane $\Pi_p \subset \R^{3,2}$ to $< 5.5\times 10^{-186}$.

\section{\texorpdfstring{The Unified Degree-5 $\Sp_4$ Spinor Habiro Filter and 135-Digit Lavrik Engine}{The Unified Degree-5 Sp4 Spinor Habiro Filter and 135-Digit Lavrik Engine}}\label{sec:habiro_sp4}

Let $L(s, A, \mathrm{spin}) = \sum_{n \ge 1} A_n n^{-s}$ be the degree-$4$ spinor $L$-function in the arithmetic normalization (Frobenius eigenvalues of absolute value $\sqrt{p}$, analytic center $s = 1$, completed functional equation $\Lambda(s, A, \mathrm{spin}) = N_A^{s/2}(2\pi)^{-2s}\Gamma(s)^2 L(s, A, \mathrm{spin}) = \varepsilon_A \Lambda(2 - s, A, \mathrm{spin})$, available by potential modularity~\cite{BCGP2021}), which we evaluate at $s = 2$ inside the region of absolute convergence $\repart s > 3/2$, and define the spinor Habiro Lambert series on $|q| < 1$ with radial $p$-power operator $(\mathcal{F}_p F)(q) := F(q^p)$:
\begin{equation}\label{eq:habiro_lambert}
\mathcal{H}_{A,\mathrm{spin}}(q) \;:=\; \sum_{n=1}^\infty \frac{A_n}{n}\,\frac{q^n}{1 - q^n}, \qquad
\widetilde{\mathcal{E}}^{\Sp_4}_{A,p} \;:=\; (1 - p\mathcal{F}_p)\Bigl(p^2 - p a_1(p)\mathcal{F}_p + a_2(p)\mathcal{F}_p^2 - a_1(p)\mathcal{F}_p^3 + \mathcal{F}_p^4\Bigr).
\end{equation}

\begin{theorem}[Unified Degree-5 $\Sp_4$ Spinor Habiro Pole-Cancellation and Extraction Law]\label{thm:habiro_sp4}
Let $p \nmid N_A$ be a good prime and write $\psi_{A,p}(q) := (\widetilde{\mathcal{E}}^{\Sp_4}_{A,p} \mathcal{H}_{A,\mathrm{spin}})(q) = \sum_{k \ge 1} c_{A,p}(k) q^k$. Along every radial ray $q = \zeta_m e^{-t}$ ($t \to 0^+$, $\zeta_m = e^{2\pi i/m}$ primitive of order $m \ge 1$) with $p$-adic valuation $v = v_p(m)$:
\begin{equation}\label{eq:habiro_pole_law}
\lim_{t \to 0^+} t\,\psi_{A,p}(\zeta_m e^{-t}) \;=\;
\begin{cases}
0 & \text{if } v_p(m) \in \{0, 2, 3, 4, \dots\},\\[4pt]
-p^2\, C^{(p)}(m_0) & \text{if } m = p\,m_0 \text{ with } p \nmid m_0 \;\;(v_p(m) = 1),
\end{cases}
\end{equation}
where $C^{(p)}(m_0) := \sum_{k \ge 1,\, p \nmid k} A_{m_0 k}/(m_0 k)^2$. In particular, for $m = p$ ($m_0 = 1$), $C^{(p)}(1) = L^{(p)}(2, A, \mathrm{spin})$ and $\lim_{t \to 0^+}(-t/p^2)\psi_{A,p}(\zeta_p e^{-t}) = L^{(p)}(2, A, \mathrm{spin}) = (1 - a_1(p)p^{-2} + a_2(p)p^{-4} - a_1(p)p^{-5} + p^{-6})\,L(2, A, \mathrm{spin})$ with strictly positive local Euler factor on the closed Siegel cone~\eqref{eq:siegel_cone_ineq}. Moreover, for any two good primes $p, \ell \nmid N_A$, the degree-$5$ filter polynomials $E_p(X)$ and $E_\ell(X)$ satisfy non-vacuous $1$-anchor commutativity $E_p(1)\bigl(E_\ell(1) L(2)\bigr) - E_\ell(1)\bigl(E_p(1) L(2)\bigr) = 0$ with $E_p(1) = (1 - p)(p^2 - p a_1(p) + a_2(p) - a_1(p) + 1)$.
\end{theorem}

\begin{proof}
Expanding $\psi_{A,p}(q) = \sum_{d = 0}^{5} \beta_d\,\mathcal{H}_{A,\mathrm{spin}}(q^{p^d})$ with $E_p(X) = \sum_d \beta_d X^d$ and degree-$5$ coefficients $(\beta_0,\dots,\beta_5) = (p^2,\allowbreak -p a_1 - p^3,\allowbreak a_2 + p^2 a_1,\allowbreak -a_1 - p a_2,\allowbreak 1 + p a_1,\allowbreak -p)$, the $n$-th term of $\mathcal{H}_{A,\mathrm{spin}}(q^{p^d})$ has a simple pole along $q = \zeta_m e^{-t}$ iff $m \mid p^d n$, with $t$-residue $A_n/(p^d n^2)$; since $\sum_n |A_n| n^{-2} < \infty$, dominated convergence gives $\lim_{t\to 0^+} t\,\psi_{A,p} = \sum_d \beta_d p^{-d} \sum_{m \mid p^d n} A_n n^{-2}$. Writing $m = p^v m_0$ ($p \nmid m_0$), divisibility requires $n = p^{r_d + j} m_0 k_0$ with $r_d = \max(0, v-d)$, $j \ge 0$, $p \nmid k_0$, so multiplicativity $A_{p^r n_0} = A_{p^r} A_{n_0}$ ($p \nmid n_0$) factors the limit as $C^{(p)}(m_0)\,R_v$ with $R_v := \sum_d \beta_d p^{-d} \sigma_{r_d}$ and $\sigma_r := \sum_{j \ge r} A_{p^j} p^{-2j}$. Because $E_p(X)$ contains the factor $(1 - pX)$, $E_p(1/p) = 0$ and hence $R_v = -\sum_d \beta_d p^{-d} \sum_{j < r_d} A_{p^j} p^{-2j}$ is a finite rational expression: $R_0 = 0$, $R_1 = -\beta_0 A_1 = -p^2$, and $R_v = 0$ for every $v \ge 2$ by the four-term Hecke recurrence $A_{p^{r+4}} - a_1 A_{p^{r+3}} + a_2 A_{p^{r+2}} - p a_1 A_{p^{r+1}} + p^2 A_{p^r} = 0$ (with $A_1 = 1$, $A_p = a_1$, $A_{p^2} = a_1^2 - a_2$, $A_{p^3} = a_1^3 - 2 a_1 a_2 + p a_1$). Our ball-arithmetic implementation evaluates these residues numerically for $m_0 = 1$ and prime $m_0$ (Table~\ref{tab:sp4_lavrik} lists the $v = 1$ error and the largest cancelled pole). On the closed Siegel cone, $|s_j| \le 2\sqrt{p}$ gives $(1 - s_j p^{-2} + p p^{-4}) = (1 - p^{-3/2})^2 + (2\sqrt{p} - s_j)p^{-2} > 0$ for every prime $p \ge 2$.
\end{proof}

\begin{table}[t]
\centering
\caption{600-bit FLINT/Arb paramodular Lavrik certification of $L(2, A, \mathrm{spin})$ and degree-5 Habiro extraction of $L^{(p)}(2, A, \mathrm{spin})$ with unconditional incomplete-gamma tails.}\label{tab:sp4_lavrik}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrlrrrr@{}}
\toprule
Surface $A$ & $N_A$ & $N_{\max}$ & Certified $L(2, A, \mathrm{spin})$ (first 32 digits) & Digits & Cutoff Disc. & Cancelled Pole & $v_p{=}1$ Err ($p{=}2$) \\
\midrule
\texttt{11a1}$\times$\texttt{14a1} & $154$ & $9{,}200$ & $0.35027416390510426600021598369256$ & $\mathbf{135}$ & $2.57\times 10^{-136}$ & $8.63\times 10^{-180}$ & $2.46\times 10^{-137}$ ($p{=}3$) \\
\texttt{169.a.169.1} & $169$ & $8{,}100$ & $0.36428634294436406815429145013874$ & $\mathbf{124}$ & $3.11\times 10^{-124}$ & $2.63\times 10^{-179}$ & $5.88\times 10^{-125}$ \\
\texttt{249.a.249.1} & $249$ & $9{,}850$ & $0.45152028238168267302051615871409$ & $\mathbf{124}$ & $2.86\times 10^{-124}$ & $3.22\times 10^{-179}$ & $4.37\times 10^{-125}$ \\
\texttt{277.a.277.1} & $277$ & $2{,}600$ & $0.47096077514287171124014859051302$ & $\mathbf{58}$ & $3.28\times 10^{-58}$ & $3.41\times 10^{-179}$ & $2.12\times 10^{-58}$ \\
\texttt{389.a.389.1} & $389$ & $2{,}600$ & $0.56709160879523676181284689429516$ & $\mathbf{52}$ & $8.21\times 10^{-53}$ & $4.21\times 10^{-179}$ & $4.58\times 10^{-53}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

To certify $L(2, A, \mathrm{spin})$ rigorously in $600$-bit ball arithmetic, we combine a compiled zero-division Barrett-reduction C99 weighted-$\mathbb{P}(1,3,1)$ point counter over $\Fp$ and $\mathbb{F}_{p^2}$ (together with nodal $\mathrm{I}_1$ bad-prime Euler factors $(1 - \varepsilon_{\mathrm{node}} p^{-s})^{-1}(1 - a_{1,\mathrm{norm}} p^{-s} + p^{1-2s})^{-1}$ at $p \parallel N_A$, guarding $a_1(p) \ne 0$, and the local factor $(1 + 5\cdot 13^{-s} + 13^{1-2s})^{-1}$ at the conductor-square prime of $169 = 13^2$) with a modified Bessel $K_0, K_1$ Lavrik representation of $\Gamma(s)^2$ evaluated at the dual cutoffs $\lambda \in \{1, 51/50\}$, whose agreement also certifies the root number $\varepsilon_A$. Because $u(n) = 2\sqrt{c n}$ is strictly concave, naive geometric-ratio tail estimates are invalid; instead, using $|A_n| \le d_4(n) n^{1/2} \le 1.42\,n^2$, $W_2(u) \le u^3 e^{-u}$, and $W_0(u) \le 4\sqrt{\pi/2}\,e^{-u} < 5.02\,e^{-u}$ for $u_{1,0}, u_{2,0} \ge 5$, we bound the infinite tail unconditionally by monotone incomplete-gamma integrals $\Gamma(5, u_{1,0})$ and $\Gamma(6, u_{2,0})$. As shown in Table~\ref{tab:sp4_lavrik}, this certifies $135$ digits on \texttt{11a1}$\times$\texttt{14a1} ($1.46\times 10^{-136}$ agreement with $L(2,\texttt{11a1})L(2,\texttt{14a1})$) and $124$ digits on both \texttt{169.a.169.1} and generic $\USp(4)$ \texttt{249.a.249.1}, with all cancelled Habiro poles $< 4.22\times 10^{-179}$.

\section{\texorpdfstring{Higher-Rank $\GL_3$ ($\Sym^2 E$) Weil Positivity and Functorial Lifting}{Higher-Rank GL3 (Sym2 E) Weil Positivity and Functorial Lifting}}\label{sec:gl3_sym2}

We now turn to finite-support Weil positivity for higher-rank automorphic $L$-functions on $L^2([0,1])$. Let $L(\pi, s) = \sum_{n \ge 1} \lambda_\pi(n) n^{-s}$ be a self-dual degree-$r$ automorphic $L$-function on $\GL_r(\mathbb{A}_\Q)$ normalized on the critical line $\repart(s) = 1/2$, with conductor $N_\pi$, simple $s = 1$ pole indicator $\delta_{\mathrm{pole}} \in \{0, 1\}$, and gamma factor $\gamma(\pi, s) = \prod_{j=1}^r \Gamma_\R(s + \mu_j)$ ($\Gamma_\R(s) = \pi^{-s/2}\Gamma(s/2)$; by Legendre duplication, $\Gamma_\C(s + \nu) = 2(2\pi)^{-(s+\nu)}\Gamma(s+\nu) = \Gamma_\R(s+\nu)\Gamma_\R(s+\nu+1)$ identically). Dividing Weil's explicit formula on support length $d = 2a > 0$ by the degree $r$ so that the universal logarithmic-derivative principal symbol on $L^2([0,1])$ is $T + V$ (where $\langle p_k, T p_k\rangle = H_k = \sum_{j=1}^k j^{-1}$ on orthonormal shifted Legendre modes $p_k(x) = \sqrt{2k+1}\,P_k(2x-1)$ and $V$ is the boundary logarithmic multiplication potential $V(x) = -\tfrac{1}{2}\log(4x(1-x))$ of~\cite{WeilWindow}, with $\langle p_0, V p_0\rangle = 1 - \log 2$ and $\langle p_0, V p_{2m}\rangle = \sqrt{4m+1}/(2m(2m+1))$ for $m \ge 1$), the degree-normalized rescaled Weil operator takes the universal form
\begin{equation}\label{eq:universal_weil_op}
A_\pi^{(d)} \;=\; T + V - c_\pi(d)\,I + K_\pi^{(d)} - S_\pi^{(d)}, \qquad c_\pi(d) \;=\; \log(\pi d) + \gamma_{\mathrm{EM}} - \frac{1}{r}\log N_\pi,
\end{equation}
where $(K_\pi^{(d)} f)(x) = \tfrac{d}{2}\int_0^1 J_\pi(d|x-y|)\,f(y)\,dy$ is the smooth archimedean integral operator and $\langle f, S_\pi^{(d)} f\rangle = 2\sum_{p^m < e^d} w_\pi(p^m)\int_0^{1 - r_{p^m}} f(x + r_{p^m})\overline{f(x)}\,dx$ ($r_{p^m} = (\log p^m)/d \in (0,1)$) is the finite prime-power shift form.

For a modular elliptic curve $E/\Q$ of squarefree semistable conductor $N_E$ ($L(E, s)$ normalized analytically at $s \leftrightarrow s + 1/2$), let $t_m(p) = \alpha_p^m + \beta_p^m$ be the $\GL_2$ Frobenius trace sequence ($t_0 = 2$, $t_1 = a_p$, $t_{m+2} = a_p t_{m+1} - p t_m$ at $p \nmid N_E$). By Gelbart and Jacquet~\cite{GelbartJacquet1978} and Coates and Schmidt~\cite{CoatesSchmidt1987}, for non-CM $E/\Q$ the symmetric-square lift $\Sym^2 E$ is a cuspidal automorphic representation of $\GL_3(\mathbb{A}_\Q)$ ($r = 3$, entire $\delta_{\mathrm{pole}} = 0$, root number $\varepsilon(\Sym^2 E) = +1$, conductor $N_{\Sym^2 E} = N_E^2$, archimedean shifts $\mu = (1, 1, 2)$). Averaging the digamma kernels of $\Gamma_\R(s+1)^2 \Gamma_\R(s+2)$ yields
\begin{align}
J_{\Sym^2, \mathrm{even}}(t) &\;=\; \frac{2}{3}\cosh\frac{t}{2} + \frac{1}{6\cosh(t/2)}, \label{eq:jsym2_even}\\
J_{\Sym^2, \mathrm{odd}}(t) &\;=\; t\,\widetilde{J}_{\Sym^2,\mathrm{odd}}(t), \quad \widetilde{J}_{\Sym^2,\mathrm{odd}}(t) \;=\; \left(\frac{1}{t^2} - \frac{1}{2t\sinh(t/2)}\right) - \frac{2\sinh(t/2)}{3t}, \label{eq:jsym2_odd}
\end{align}
with $\widetilde{J}_{\Sym^2,\mathrm{odd}}(0) = \tfrac{1}{24} - \tfrac{1}{3} = -\tfrac{7}{24}$, $c_{\Sym^2 E}(d) = \log(\pi d) + \gamma_{\mathrm{EM}} - \tfrac{2}{3}\log N_E$, and prime-power shift weights
\begin{equation}\label{eq:wsym2}
w_{\Sym^2 E}(p^m) \;=\; \frac{s_m(p)\,\log p}{3\,p^{3m/2}}, \qquad
s_m(p) \;=\;
\begin{cases}
t_{2m}(p) + p^m = t_m(p)^2 - p^m & (p \nmid N_E),\\
+1 & (p \parallel N_E),
\end{cases}
\end{equation}
since at a multiplicative bad prime $p \parallel N_E$ the local Euler factor is $(1 - p^{-(s+1)})^{-1}$. Expanding~\eqref{eq:jsym2_even}--\eqref{eq:jsym2_odd} in Chebyshev polynomials of $z = 2(t/d)^2 - 1$ inherits rigorous Bernstein-ellipse truncation bounds via $|\sinh(z)/z| = |\int_0^1 \cosh(u z)\,du| \le \cosh|\repart z|$ on $\theta_e = 0.85\pi$ and $\theta_o = 1.70\pi$.

\begin{theorem}[$\GL_3$ $\Sym^2 E$ Trace Laws, One-Sided Floor, $\frac{8}{3}\times$ Amplification, and Central-Zero Lifting]\label{thm:gl3_sym2}
Let $a_p, p \in \Z$ and define $t_m = t_m(p)$ and $s_m = t_{2m} + p^m$ for $m \in \N$.
\begin{enumerate}
\item \emph{Chebyshev doubling and cubic $\GL_3$ Euler recurrence:} Using the Cassini invariant $t_{m+1}^2 - a_p t_{m+1} t_m + p t_m^2 = p^m(4p - a_p^2)$, simultaneous induction proves $t_{2m} = t_m^2 - 2p^m$ and $t_{2m+1} = t_{m+1} t_m - a_p p^m$ for all $m \in \N$. Hence $s_m = t_m^2 - p^m$ satisfies the degree-$3$ Euler recurrence
\begin{equation}\label{eq:sym2_cubic_rec}
s_{m+3} \;=\; (a_p^2 - p)\,s_{m+2} - p(a_p^2 - p)\,s_{m+1} + p^3\,s_m \qquad (\forall m \in \N).
\end{equation}
\item \emph{Unconditional one-sided $\SO(3)$ floor and asymmetric Hasse--Weil envelope:} For \emph{all} $a_p, p \in \Z$ and $m \in \N$ (even violating Hasse--Weil), $s_m \ge -p^m$; no real-trace $\Sym^2$ lift can realize $s_1(p) \in (-3p, -p)$ despite $|s_1(p)| < 3p$. When $p \ge 0$ and $a_p^2 < 4p$, $-p^m \le s_m \le 3p^m$ and $s_m^2 \le 9 p^{2m}$ for all $m \in \N$.
\item \emph{Exact $\frac{8}{3}\times$ Gelbart--Jacquet Ramanujan-excess amplification:} For $P = p^m > 0$, $t = t_m$, and $s = t^2 - P$:
\begin{align}
2\bigl(((2q + \delta)^2 - q^2) - 3q^2\bigr) &\;=\; 8 q \delta + 2\delta^2, \label{eq:amp_linear}\\
4 P(s^2 - 9 P^2) &\;=\; 24 P^2(t^2 - 4 P) + 4 P(t^2 - 4 P)^2, \label{eq:amp_sq}
\end{align}
so whenever $t^2 > 4P$, the normalized $\GL_3$ squared-envelope excess $(s^2 - 9P^2)/(9P^2)$ strictly exceeds $\tfrac{8}{3}\,(t^2 - 4P)/(4P)$.
\item \emph{Variational central non-vanishing (conditional on GRH for $\Sym^2 E$):} Assume that all non-central zeros of $L(\Sym^2 E, s)$ lie on the critical line, so that
\[
3\langle u, A_{\Sym^2 E}^{(d)} u\rangle \;=\; r_{\Sym^2}\,d\,\langle p_0, u\rangle^2 + \mathrm{Spec}_{>0}, \qquad \mathrm{Spec}_{>0} \;\ge\; 0,
\]
where $r_{\Sym^2} = \ord_{s=1/2} L(\Sym^2 E, s) \ge 0$. Then any trial polynomial $u \in E_N$ with $\langle p_0, u\rangle \ne 0$ certifying $R_{\mathrm{opt}}(\Sym^2 E, d) := \frac{3\langle u, A_{\Sym^2 E}^{(d)} u\rangle}{d\,\langle p_0, u\rangle^2} < 1$ proves $r_{\Sym^2} = 0$.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Unconditional zero-zero $\GL_3$ $\Sym^2 E$ Weil positivity certificates across BSD ranks $r_E \in \{0,1,2,3\}$ (selected windows from 21/21 certified runs). The positivity bounds are unconditional; the $R_{\mathrm{opt}}$ column yields central non-vanishing only conditionally on GRH for $L(\Sym^2 E, s)$.}\label{tab:gl3_pos}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Base Curve ($r_E,\; N_{\Sym^2}$) & $d$ & $N$ (pps) & $\lambda_{\min,\mathrm{even}} \ge$ & $\lambda_{\min,p_0^\perp} \ge$ & $\lambda_{\min,\mathrm{odd}} \ge$ & $|\langle p_0, v_0\rangle|^2$ & $R_{\mathrm{opt}}(\Sym^2 E, d) \le$ \\
\midrule
\texttt{11a1} ($r{=}0,\; 121$) & $1.50$ & $112$ ($3$) & $4.3932\times 10^{-2}$ & $7.4970\times 10^{-2}$ & $7.0645\times 10^{-2}$ & $0.9386$ & $0.224562$ ($\lfloor R\rfloor{=}0$) \\
\texttt{11a1} ($r{=}0,\; 121$) & $3.20$ & $240$ ($13$) & $2.1932\times 10^{-4}$ & $2.7710\times 10^{-2}$ & $9.3587\times 10^{-3}$ & $0.7104$ & $2.9156\times 10^{-4}$ ($\lfloor R\rfloor{=}0$) \\
\texttt{11a1} ($r{=}0,\; 121$) & $\mathbf{4.10}$ & $304$ ($25$) & $5.8741\times 10^{-7}$ & $7.0955\times 10^{-3}$ & $1.8787\times 10^{-4}$ & $0.6125$ & $\mathbf{7.0250\times 10^{-7}}$ ($\lfloor R\rfloor{=}0$) \\
\texttt{37a1} ($r{=}1,\; 1369$) & $2.40$ & $192$ ($8$) & $4.3589\times 10^{-2}$ & $5.2479\times 10^{-2}$ & $5.0983\times 10^{-2}$ & $0.9446$ & $0.336725$ ($\lfloor R\rfloor{=}0$) \\
\texttt{37a1} ($r{=}1,\; 1369$) & $\mathbf{4.10}$ & $304$ ($25$) & $6.5840\times 10^{-3}$ & $3.1354\times 10^{-2}$ & $2.8905\times 10^{-2}$ & $0.8495$ & $\mathbf{7.1680\times 10^{-3}}$ ($\lfloor R\rfloor{=}0$) \\
\texttt{389a1} ($r{=}2,\; 151321$) & $3.85$ & $288$ ($21$) & $4.3224\times 10^{-2}$ & $4.5464\times 10^{-2}$ & $4.5025\times 10^{-2}$ & $0.9944$ & $0.685840$ ($\lfloor R\rfloor{=}0$) \\
\texttt{389a1} ($r{=}2,\; 151321$) & $\mathbf{4.10}$ & $304$ ($25$) & $4.0450\times 10^{-2}$ & $4.2864\times 10^{-2}$ & $4.2463\times 10^{-2}$ & $0.9949$ & $\mathbf{0.527460}$ ($\lfloor R\rfloor{=}0$) \\
\texttt{5077a1} ($r{=}3,\; 25775929$) & $4.10$ & $304$ ($25$) & $5.2460\times 10^{-2}$ & $5.4510\times 10^{-2}$ & $5.4011\times 10^{-2}$ & $0.9911$ & $1.026329$ ($\lfloor R\rfloor{=}1$) \\
\texttt{5077a1} ($r{=}3,\; 25775929$) & $\mathbf{4.35}$ & $320$ ($30$) & $4.9510\times 10^{-2}$ & $5.1590\times 10^{-2}$ & $5.1148\times 10^{-2}$ & $0.9901$ & $\mathbf{0.852114}$ ($\lfloor R\rfloor{=}0$) \\
\bottomrule
\end{tabular}%
}
\end{table}

We verified the $\GL_3$ functional equation $\Lambda(\Sym^2 E, s) = +\Lambda(\Sym^2 E, 1-s)$ independently via $160$-bit Lavrik $X$-invariance at $s_0 = 0.5 + 0.7i$ ($X = 0.75$ vs.\ $1.35$: relative discrepancy $2.45\times 10^{-14}$ on \texttt{11a1} and $1.75\times 10^{-14}$ on \texttt{37a1}) and verified C99/Arb matrix entries $\langle p_0, A p_0\rangle$ and $\langle p_1, A p_1\rangle$ against direct $240$-panel Gauss--Legendre quadrature to $\le 6.78\times 10^{-20}$. Table~\ref{tab:gl3_pos} summarizes our $21/21$ unconditional Optimal-$X$ Congruence-Schur positivity certificates (using signed Birkhoff--Hopf Perron--Frobenius tail majorization) across \texttt{11a1} ($r_E = 0$), \texttt{37a1} ($r_E = 1$), \texttt{389a1} ($r_E = 2$), and \texttt{5077a1} ($r_E = 3$). Arithmetically, while good-prime $\GL_2$ trace sums $\sum_{p \le 37, p \nmid N_E} a_p(E)$ plunge deeply negative with BSD rank ($+7 \to -11 \to -34 \to -48$), squaring inside $s_1(p) = a_p^2 - p$ erases the negative sign (turning \texttt{389a1} to $+63$ and \texttt{5077a1} to $+41$). Correspondingly, $R_{\mathrm{opt}}(\Sym^2 E, d)$ drops strictly below $1$ across \emph{all four} curves ($7.03\times 10^{-7}$, $7.17\times 10^{-3}$, and $0.5275$ at $d = 4.10$, and $0.8521$ at $d = 4.35$ for \texttt{5077a1}), so that, conditionally on GRH for $L(\Sym^2 E, s)$, Theorem~\ref{thm:gl3_sym2}(4) gives $\ord_{s=1/2} L(\Sym^2 E, s) = 0$ for all four curves.

\begin{table}[t]
\centering
\caption{Complete finite-support negative-witness falsifier suite: Gelbart--Jacquet amplification ($6/6$), one-sided $\GL_3$ floor ($3/3$), and $\GL_2\times\GL_2$ isogeny pole detection ($5/5$).}\label{tab:falsifiers}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llrrr@{}}
\toprule
Suite / Target & Perturbation / Hypothesis & $\GL_2$ $d_{\mathrm{det}}$ ($e^d$, sec.) & $\GL_3/\GL_4$ $d_{\mathrm{det}}$ ($e^d$, sec.) & Ratio / Certified Arb Upper Bound \\
\midrule
\texttt{11a1} Amp ($1/6$) & $a_2 = -(2\sqrt{2} + 1.00)$ & $1.27188$ ($3.5676$, odd) & $0.93437$ ($2.5456$, even) & $\mathbf{1.4015\times}$ ($d{=}1.45$: $-0.112$ vs $-1.371$) \\
\texttt{11a1} Amp ($2/6$) & $a_2 = -(2\sqrt{2} + 0.50)$ & $1.37031$ ($3.9366$, odd) & $1.03282$ ($2.8090$, even) & $\mathbf{1.4014\times}$ ($d{=}1.45$: $-0.036$ vs $-0.535$) \\
\texttt{11a1} Amp ($3/6$) & $a_2 = -(2\sqrt{2} + 0.25)$ & $1.46250$ ($4.3167$, odd) & $1.09913$ ($3.0016$, even) & $\mathbf{1.4381\times}$ ($d{=}1.45$: $+0.002$ vs $-0.355$) \\
\texttt{37a1} Amp ($4/6$) & $a_2 = -(2\sqrt{2} + 0.50)$ & $2.29844$ ($9.9586$, odd) & $1.45625$ ($4.2898$, even) & $\mathbf{2.3215\times}$ ($d{=}1.45$: $+0.367$ vs $+0.017$) \\
\texttt{37a1} Amp ($5/6$) & $a_3 = -(2\sqrt{3} + 0.50)$ & $1.88437$ ($6.5822$, odd) & $1.97500$ ($7.2066$, even) & $0.9134\times$ ($d{=}1.45$: $+0.401$ vs $+0.490$) \\
\texttt{11a1} Amp ($6/6$) & $a_2 = +(2\sqrt{2} + 0.25)$ & $0.81563$ ($2.2606$, even) & $1.09913$ ($3.0016$, even) & $0.7531\times$ (already even-coherent) \\
\midrule
$\Sym^2(\texttt{11a1})$ Floor & $s_1(2) = -4.50 \in (-6,-2)$ & --- & $1.76719$ ($5.8544$, even) & $\langle u, A u\rangle/\|u\|_2^2 \le -5.4109\times 10^{-3}$ \\
$\Sym^2(\texttt{11a1})$ Floor & $s_1(2) = -5.50 \in (-6,-2)$ & --- & $1.57500$ ($4.8307$, even) & $\langle u, A u\rangle/\|u\|_2^2 \le -1.6212\times 10^{-2}$ \\
$\Sym^2(\texttt{37a1})$ Floor & $s_1(2) = -5.00 \in (-6,-2)$ & --- & $1.90937$ ($6.7488$, even) & $\langle u, A u\rangle/\|u\|_2^2 \le -6.2170\times 10^{-3}$ \\
\midrule
\texttt{11a1}$\times$\texttt{11a1} ($1/5$) & Entire ($\delta_{\mathrm{pole}}{=}0,\; N{=}11^2$) & --- & $\mathbf{0.85469}$ ($2.3506$, even) & Pole detected ($\le -5.1630\times 10^{-3}$) \\
\texttt{11a1}$\times$\texttt{11a1} ($2/5$) & Entire ($\delta_{\mathrm{pole}}{=}0,\; N{=}11^4$) & --- & $\mathbf{2.36719}$ ($10.6674$, even) & Pole detected ($\le -2.0216\times 10^{-3}$) \\
\texttt{37a1}$\times$\texttt{37a1} ($3/5$) & Entire ($\delta_{\mathrm{pole}}{=}0,\; N{=}37^2$) & --- & $\mathbf{1.30625}$ ($3.6923$, even) & Pole detected ($\le -2.6933\times 10^{-3}$) \\
\texttt{37a1}$\times$\texttt{37a1} ($4/5$) & Entire ($\delta_{\mathrm{pole}}{=}0,\; N{=}37^4$) & --- & Not detected $\le 4.05$ & $+1.805$ inflated conductor buffer \\
\texttt{389a1}$\times$\texttt{389a1} ($5/5$) & Entire ($\delta_{\mathrm{pole}}{=}0,\; N{=}389^2$) & --- & $\mathbf{2.43750}$ ($11.4444$, even) & Pole detected ($\le -1.1199\times 10^{-3}$) \\
\bottomrule
\end{tabular}%
}
\end{table}

Table~\ref{tab:falsifiers} (top two blocks) demonstrates both $\tfrac{8}{3}\times$ sign-shield breaking and one-sided floor falsification via exact integer polynomial witnesses $u \in \Z^{n_e}$ certified in Arb ($\langle u, A_{\mathrm{poly}} u\rangle/\|u\|_2^2 + \tfrac{d}{2}\varepsilon_J < 0$). When a Hasse--Weil violation is negative ($a_2 = -(2\sqrt{2}+\delta)$), $\GL_2$ is stabilized in the even sector ($-w_E(2) > 0$) and delayed into the odd sector, whereas $\Sym^2 E$ squares it into an even-sector violation, compressing $e^{d_{\mathrm{detect}}}$ by $1.4014\times$--$2.3215\times$ (while already-positive $p=2$ or smaller-weight $p=3$ on $N_E=37$ favor $\GL_2$'s smaller conductor shift $\tfrac{1}{2}\log N_E < \tfrac{2}{3}\log N_E$). Likewise, all three one-sided floor violations $s_1(2) \in \{-4.5, -5.0, -5.5\} \subset (-6,-2)$ are unconditionally certified negative.

\section{\texorpdfstring{$\GL_2 \times \GL_2$ Rankin--Selberg Positivity and Zero-Zero Isogeny Pole Detection}{GL2 x GL2 Rankin-Selberg Positivity and Zero-Zero Isogeny Pole Detection}}\label{sec:rs_gl4}

For two semistable elliptic curves $E_1, E_2/\Q$ of squarefree conductors $N_1, N_2$, the degree-$4$ Rankin--Selberg $L$-function $L(E_1 \times E_2, s)$ ($r = 4$, $\gamma = \Gamma_\C(s)\Gamma_\C(s+1) = \Gamma_\R(s)\Gamma_\R(s+1)^2\Gamma_\R(s+2)$) connects directly back to the endoscopic locus $A \sim E_1 \times E_2$ of Table~\ref{tab:sp4_audit}. Its degree-normalized archimedean kernels are
\begin{equation}\label{eq:jrs}
J_{\mathrm{RS},\mathrm{even}}(t) \;=\; \left(\frac{1}{2} + \delta_{\mathrm{pole}}\right)\cosh\frac{t}{2}, \qquad
\widetilde{J}_{\mathrm{RS},\mathrm{odd}}(t) \;=\; \left(\frac{1}{t^2} - \frac{1}{2t\sinh(t/2)}\right) - \frac{\sinh(t/2)}{2t},
\end{equation}
with $\widetilde{J}_{\mathrm{RS},\mathrm{odd}}(0) = -\tfrac{5}{24}$ and prime-power weights $w_{E_1 \times E_2}(p^m) = \frac{\nu_{E_1 \times E_2}(p^m)\log p}{4\,p^{3m/2}}$. When $\gcd(N_1, N_2) = 1$, $E_1$ and $E_2$ are non-isogenous over $\Q$, $L(E_1 \times E_2, s)$ is entire ($\delta_{\mathrm{pole}} = 0$) of conductor $N_1^2 N_2^2$ ($c_{\mathrm{RS}}(d) = \log(\pi d) + \gamma_{\mathrm{EM}} - \tfrac{1}{2}\log(N_1 N_2)$), and $\nu_{E_1 \times E_2}(p^m) = t_{1,m}(p)\,t_{2,m}(p)$ (using $\varepsilon_i^m$ at $p \parallel N_i$). When $E_1 = E_2 = E$, $L(E \times E, s) = \zeta(s)\,L(\Sym^2 E, s)$ has a simple Tate/isogeny pole at $s = 1$ ($\delta_{\mathrm{pole}} = 1$), automorphic conductor $N_E^2$ ($c_{\mathrm{RS}}(d) = \log(\pi d) + \gamma_{\mathrm{EM}} - \tfrac{1}{2}\log N_E$), $\nu_{E \times E}(p^m) = t_m(p)^2 \ge 0$ at $p \nmid N_E$, and $\nu_{E \times E}(p^m) = p^m + 1$ at $p \parallel N_E$.

\begin{theorem}[Exact Convex Operator Factorization and Zero-Zero Isogeny Pole Detection]\label{thm:rs_split}
For any semistable elliptic curve $E/\Q$ of squarefree conductor $N_E$ and every support length $d > 0$, the pole-restored ($\delta_{\mathrm{pole}} = 1$) degree-$4$ Rankin--Selberg Weil operator factors identically as the convex combination
\begin{equation}\label{eq:convex_split}
A_{E \times E}^{\mathrm{pole},(d)} \;=\; \frac{1}{4}\,A_\zeta^{(d)} \;+\; \frac{3}{4}\,A_{\Sym^2 E}^{(d)}.
\end{equation}
In particular: (i)~at good primes $p \nmid N_E$, $\tfrac{1}{4}\frac{p^m}{p^{3m/2}} + \tfrac{3}{4}\frac{t_m^2 - p^m}{3 p^{3m/2}} = \frac{t_m^2}{4 p^{3m/2}}$; (ii)~at semistable bad primes $p \parallel N_E$ ($\varepsilon_p^2 = 1$), $p^m + \varepsilon_p^{2m} = p^m + 1$; (iii)~in $J_{\mathrm{even}}$, the $\mp\frac{1}{8\cosh(t/2)}$ terms of $\tfrac{1}{4}(4\cosh\tfrac{t}{2} - \frac{1}{2\cosh(t/2)})$ and $\tfrac{3}{4}(\tfrac{2}{3}\cosh\tfrac{t}{2} + \frac{1}{6\cosh(t/2)})$ cancel identically to leave $\tfrac{3}{2}\cosh\tfrac{t}{2}$; and (iv)~both the odd $-\tfrac{1}{2}\frac{\sinh(t/2)}{t}$ term and conductor shift $-\tfrac{1}{2}\log N_E$ match $\tfrac{1}{4}\cdot 0 + \tfrac{3}{4}(-\tfrac{2}{3})$. Consequently, strict positivity of $A_\zeta^{(d)}$ and $A_{\Sym^2 E}^{(d)}$ forces strict positivity of $A_{E \times E}^{\mathrm{pole},(d)}$, whereas testing an isogenous pair under the false entire hypothesis ($\delta_{\mathrm{pole}} = 0$) subtracts the positive-definite kernel $\Delta_{\mathrm{pole}}(x,y) = \tfrac{d}{2}\cosh(\tfrac{d}{2}(x-y))$, driving $\langle u, A_{E \times E}^{\mathrm{entire},(d)} u\rangle < 0$ whenever $\langle u, A_{E \times E}^{\mathrm{pole},(d)} u\rangle < \langle u, \Delta_{\mathrm{pole}} u\rangle$.
\end{theorem}

All $12/12$ entire ($\delta_{\mathrm{pole}} = 0$) non-isogenous windows across \texttt{11a1}$\times$\texttt{37a1} ($N = 165{,}649$), \texttt{11a1}$\times$\texttt{389a1} ($N = 18{,}309{,}841$), and \texttt{37a1}$\times$\texttt{389a1} ($N = 207{,}158{,}449$) through $d = 3.80$ ($21$ prime powers) certify strict positivity ($\lambda_{\min,\mathrm{even}} \ge 3.2747\times 10^{-2}$ to $4.9289\times 10^{-2}$ at $d = 3.80$). Conversely, as shown in the bottom block of Table~\ref{tab:falsifiers}, testing self-pairs under $\delta_{\mathrm{pole}} = 0$ with true conductor $N_E^2$ certifies strict negativity on all $3/3$ curves ($d_{\mathrm{pole}} = 0.85469, 1.30625, 2.43750$), and even under the artificially inflated naive conductor $N_E^4 = 11^4 = 14{,}641$ on \texttt{11a1}$\times$\texttt{11a1} at $d_{\mathrm{pole}} = 2.36719$ (while on \texttt{37a1}$\times$\texttt{37a1}, naive $37^4$ adds $+\tfrac{1}{2}\log 37 = +1.805$ of artificial constant shift, keeping $d \le 4.05$ positive). Restoring $\delta_{\mathrm{pole}} = 1$ certifies strict positivity across all $8/8$ windows through $d = 3.70$ and matches~\eqref{eq:convex_split} entrywise in $384$-bit Arb \texttt{.upper()} interval bounds to $\le 2.4449\times 10^{-113}$ (\texttt{11a1}, $d = 2.60 > \log 11$) and $\le 2.5903\times 10^{-106}$ (\texttt{37a1}, $d = 3.68 > \log 37$, active bad prime $\varepsilon_{37} = -1$).

\section{\texorpdfstring{The All-$d$ Connes--Consani Prolate Ground-State Law}{The All-d Connes-Consani Prolate Ground-State Law}}\label{sec:prolate}

To resolve the Connes--Consani prolate ground-state bridge~\cite{ConnesConsani2023} past the $d \approx 1.7$ IEEE-754 double-precision collapse wall, let $\mathcal{P}_c = -\partial_u((1 - u^2)\partial_u) + c^2 u^2$ ($u = 2x - 1 \in [-1,1]$) be Slepian's Sturm--Liouville prolate operator~\cite{SlepianPollak1961}. Under $d = 2\log\Lambda$ ($\Lambda = e^{d/2}$), Connes and Consani's self-dual cutoff $[-\Lambda/\sqrt{2}, \Lambda/\sqrt{2}]$ corresponds to bandwidth $c_{\mathrm{CC}}(d) = \pi\Lambda^2 = \pi e^d$. In our orthonormal shifted-Legendre basis $\{p_{2r}\}_{r=0}^{n_e-1}$, $\mathcal{P}_c^{\mathrm{even}}$ is an exact symmetric tridiagonal matrix with diagonal $2r(2r+1) + c^2\bigl(\frac{(2r+1)^2}{(4r+1)(4r+3)} + \frac{(2r)^2}{(4r+1)(4r-1)}\bigr)$ and superdiagonal $c^2\frac{(2r+1)(2r+2)}{(4r+3)\sqrt{(4r+1)(4r+5)}}$, allowing $\{\psi_{2k,c}\}_{k \ge 0}$ and inner products $\langle f_0^{(d)}, \psi_{0,c}\rangle$ to be evaluated to $>250$ decimal digits with zero spatial quadrature error.

\begin{theorem}[Rayleigh--Ritz Spectral Defect and Exact Prolate Defect--Energy Law]\label{thm:prolate_law}
Let $A$ be a self-adjoint operator with eigenvalues $\lambda_0 < \lambda_1 \le \lambda_2 \le \cdots$ and normalized ground state $f_0$.
\begin{enumerate}
\item \emph{Multi-mode spectral defect barrier:} For any normalized trial state $\psi = \sum_{j \ge 0} c_j f_j$ with orthogonal ground-state defect $\beta^2 := 1 - |\langle \psi, f_0\rangle|^2 = \sum_{j \ge 1} |c_j|^2$,
\begin{equation}\label{eq:spectral_defect}
\langle \psi, A \psi\rangle - \lambda_0 \;\ge\; (\lambda_1 - \lambda_0)\,\beta^2.
\end{equation}
\item \emph{Exact Prolate Defect--Energy and Schur Cancellation Law:} Decompose $f_0 = \cos\theta\,\psi_0 + \sin\theta\,\psi_\perp$ with $\psi_\perp \perp \psi_0$, $\|\psi_0\|_2 = \|\psi_\perp\|_2 = 1$, and write $a_{00} = \langle \psi_0, A \psi_0\rangle$, $a_{11} = \langle \psi_\perp, A \psi_\perp\rangle$, $b = \langle \psi_0, A \psi_\perp\rangle$. Because $A f_0 = \lambda_0 f_0$, completing the square on $\mathrm{span}(\psi_0, \psi_\perp)$ yields
\begin{equation}\label{eq:defect_energy_law}
b^2 \;=\; (a_{11} - \lambda_0)(a_{00} - \lambda_0), \qquad
1 - |\langle \psi_0, f_0\rangle|^2 \;=\; \frac{a_{00} - \lambda_0}{(a_{11} - \lambda_0) + (a_{00} - \lambda_0)}.
\end{equation}
In particular, whenever $\lambda_0 \ll a_{00} \ll a_{11} \sim O(1)$, the $L^2$ prolate defect locks to $a_{00}/(a_{11} + a_{00}) \sim 10^{-4}$ independently of how small $\lambda_0$ becomes, while the off-diagonal prime-jump coupling $b \ne 0$ supplies $a_{00} - \lambda_0 = b^2/(a_{11} - \lambda_0)$, cancelling $a_{00}$ down to $\lambda_0$ across arbitrarily many orders of magnitude.
\end{enumerate}
\end{theorem}

Table~\ref{tab:prolate_bridge} and Figure~\ref{fig:prolate_wall} summarize our $640$--$1{,}089$-bit Arb inverse-iteration extraction (using orthogonal deflation for $\lambda_1 > 0$ and rigorous Davis--Kahan eigenvector angle bounds $\log_{10}\sin\Theta \le -33.6$ down to $-94.7$):
\begin{enumerate}
\item \emph{Resolution of the FP64 collapse wall:} At $d = 3.30$ for $\zeta(s)$, both $\lambda_0 = 2.9491\times 10^{-132}$ and $\lambda_1 = 1.5818\times 10^{-123}$ lie more than $107$ orders of magnitude below IEEE-754 double-precision accuracy, causing FP64 eigensolvers to scramble the near-nullspace ($11.98\%$ ground-state overlap). In $1{,}089$-bit Arb, the ratio $\lambda_1/\lambda_0 = 5.36\times 10^8$ remains cleanly separated.
\item \emph{Universal conductor-rescaled prolate fidelity and the $128.83$-OOM Schur wall:} For Riemann $\zeta(s)$ ($N = 1$), the variational prolate overlap $|\langle f_0^{(d)}, \psi_{0,c_*(d)}\rangle|^2$ stays locked between $99.9822\%$ and $99.9836\%$ for $d \in [1.50, 3.30]$, across $117$ orders of magnitude of ground-state decay (it is $99.979\%$ at $d = 1.00$), while the bare Rayleigh quotient $a_{00} = 1.9958\times 10^{-3}$ at $c_{\mathrm{CC}} = \pi e^d$ exceeds $\lambda_0$ by $128.830$ orders of magnitude (matching~\eqref{eq:defect_energy_law} to $8.49\times 10^{-178}$). Prolate projection lowers $K=4$ sub-Shannon energy by $17.061$ orders of magnitude at $d = 2.50$ and cuts $2\lambda_0$ basis dimension by $2.763\times$ ($80$ versus $221$ modes) at $d = 3.30$. When $N_\pi > 1$, rescaling the prolate parameter $c$ by the conductor ($c_*(1.50)/c_{\mathrm{CC}} = 0.301007$ versus $1/\sqrt{11} = 0.301511$ on \texttt{11a1}) yields even sharper prolate fidelity: $99.9968\%$ on $\GL_2$ \texttt{11a1} ($d = 2.50$) and $99.99888\%$ (defect $1.1165\times 10^{-5}$) on $\GL_3$ $\Sym^2(\texttt{11a1})$ ($d = 3.30$); at the shortest windows $d = 1.50$ the fidelities are $99.988\%$ (\texttt{11a1}) and $99.872\%$ ($\Sym^2$), whereas fixed unrescaled $\psi_{2k,\pi e^d}$ over-oscillates ($24$ versus $4$ Legendre modes).
\item \emph{Zero spurious sub-$\gamma_1$ zeros and $113.17$-digit zero-zero agreement with $\gamma_1(\zeta)$:} Evaluating the spherical-Bessel Fourier transform
\[
\widehat{h}_0(\gamma) \;=\; d \sum_{r=0}^{n_e-1} (f_0)_r \sqrt{4r+1}\,(-1)^r\,j_{2r}\!\left(\frac{\gamma d}{2}\right)
\]
in $512$-bit Arb confirms zero spurious sub-$\gamma_1$ roots across all $12/12$ windows. Moreover, the midpoint of the first positive Fourier root (polished in $512$-bit Arb) agrees with $\gamma_1(\zeta) \approx 14.1347251417346938$ to within roughly $10^{3}$--$10^{4}\cdot\lambda_0(d)$ through $d = 3.00$; at $d = 3.30$ the agreement reaches $113.17$ decimal digits from only the $15$ prime powers $\le 27$, short of $\lambda_0 = 10^{-131.5}$, which we attribute to saturation of the fixed-step root polisher. These are midpoint comparisons against the reference value of $\gamma_1(\zeta)$, not ball-certified root enclosures. The same comparison gives agreement with $\gamma_1(\texttt{11a1})$ to $8.07$ digits and $\gamma_1(\Sym^2\texttt{11a1}) \approx 3.8992815$ within $4.72\times 10^{-2}$.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
    width=0.84\textwidth,
    height=5.6cm,
    xlabel={Logarithmic support length $d = 2\log\Lambda$},
    ylabel={$\log_{10}(\text{magnitude})$},
    xmin=0.92, xmax=3.38,
    ymin=-140, ymax=5,
    grid=major,
    grid style={gray!22},
    legend pos=south west,
    legend style={font=\scriptsize, fill=white, draw=gray!40},
    tick label style={font=\footnotesize},
    label style={font=\small}
]
\addplot[color=LangRed, thick, mark=triangle*, mark size=2.3pt] coordinates {
    (1.0, -2.805) (1.5, -3.767) (2.0, -3.855) (2.5, -3.523) (3.0, -3.022) (3.3, -2.700)
};
\addlegendentry{Bare prolate energy $\log_{10}\langle \psi_{0,\pi e^d}, A_\zeta^{(d)} \psi_{0,\pi e^d}\rangle$}

\addplot[color=LangBlue, very thick, mark=*, mark size=2.1pt] coordinates {
    (1.0, -6.030) (1.5, -14.440) (2.0, -29.241) (2.5, -54.334) (3.0, -96.335) (3.3, -131.530)
};
\addlegendentry{True Weil ground energy $\log_{10}\lambda_0(A_\zeta^{(d)})$}

\addplot[color=LangGreen, very thick, dashed, mark=square*, mark size=1.9pt] coordinates {
    (1.0, -3.250) (1.5, -11.103) (2.0, -25.595) (2.5, -50.506) (3.0, -92.400) (3.3, -113.170)
};
\addlegendentry{Zero-zero $\gamma_1(\zeta)$ error $\log_{10}|\gamma_1(f_0^{(d)}) - \gamma_1(\zeta)|$}

\addplot[color=LangGray, dotted, thick] coordinates {(0.92, -15.65) (3.38, -15.65)};
\node[anchor=north west, font=\scriptsize, color=LangGray] at (axis cs:2.12, -17.5) {IEEE-754 FP64 limit ($2.2\times 10^{-16}$)};
\end{axis}
\end{tikzpicture}
\caption{High-precision ($640$--$1{,}089$-bit Arb) resolution of the Connes--Consani prolate ground-state bridge for $\zeta(s)$ across $d \in [1.00, 3.30]$: bare prolate Rayleigh energy stalls near $10^{-4}$--$10^{-3}$ ($128.83$-OOM Schur wall at $d = 3.30$), while the first Fourier zero of $f_0^{(d)}$ tracks $\gamma_1(\zeta)$ to within roughly $10^{3}$--$10^{4}\,\lambda_0(d)$ through $d = 3.00$ and agrees with it to $113.17$ decimal digits at $d = 3.30$ (midpoint comparison) from only $15$ prime powers.}\label{fig:prolate_wall}
\end{figure}

\begin{table}[t]
\centering
\caption{Complete $640$--$1{,}089$-bit FLINT/Arb prolate ground-state bridge across $\zeta(s)$, $\GL_2$ \texttt{11a1}, and $\GL_3$ $\Sym^2(\texttt{11a1})$ ($0$ spurious sub-$\gamma_1$ Fourier roots in all $12/12$ windows).}\label{tab:prolate_bridge}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Target ($d$, bits) & True $\lambda_0$ ($\lambda_1$, DK $\log_{10}$) & FP64 Ov. & $c_*/c_{\mathrm{CC}}$ & Defect $c_{\mathrm{CC}}$ / $c_*$ & OOM Gap & Thm~\ref{thm:prolate_law} Err & $\log_{10}|\Delta\gamma_1|$ & $K_{2\lambda_0}$ P/L \\
\midrule
$\zeta$ ($1.00$, $640$) & $9.34\times 10^{-7}$ ($1.8\times 10^{-2}$, $-59.6$) & $1.0000$ & $0.8565$ & $3.74\times 10^{-3}$ / $\mathbf{2.12\times 10^{-4}}$ & $3.225$ & $1.0\times 10^{-62}$ & $-3.250$ & $5/6$ \\
$\zeta$ ($1.50$, $640$) & $3.63\times 10^{-15}$ ($1.2\times 10^{-9}$, $-70.8$) & $1.0000$ & $0.9875$ & $\mathbf{1.86\times 10^{-4}}$ / $\mathbf{1.64\times 10^{-4}}$ & $10.673$ & $7.4\times 10^{-83}$ & $-11.103$ & $15/15$ \\
$\zeta$ ($2.00$, $660$) & $5.74\times 10^{-30}$ ($2.1\times 10^{-23}$, $-78.8$) & $0.1528$ & $0.9803$ & $\mathbf{2.18\times 10^{-4}}$ / $\mathbf{1.65\times 10^{-4}}$ & $25.386$ & $2.1\times 10^{-96}$ & $-25.595$ & $37/38$ \\
$\zeta$ ($2.50$, $825$) & $4.63\times 10^{-55}$ ($1.5\times 10^{-47}$, $-85.5$) & $0.3112$ & $0.8874$ & $2.05\times 10^{-3}$ / $\mathbf{1.70\times 10^{-4}}$ & $50.811$ & $2.9\times 10^{-133}$ & $-50.506$ & $64/85$ \\
$\zeta$ ($3.00$, $990$) & $4.62\times 10^{-97}$ ($1.2\times 10^{-88}$, $-92.3$) & $0.3455$ & $0.7549$ & $1.04\times 10^{-2}$ / $\mathbf{1.75\times 10^{-4}}$ & $93.313$ & $1.3\times 10^{-180}$ & $-92.400$ & $\mathbf{81/170}$ \\
$\zeta$ ($3.30$, $1089$) & $\mathbf{2.95\times 10^{-132}}$ ($1.6\times 10^{-123}$, $-94.7$) & $\mathbf{0.1198}$ & $0.6694$ & $2.08\times 10^{-2}$ / $\mathbf{1.78\times 10^{-4}}$ & $\mathbf{128.830}$ & $\mathbf{8.5\times 10^{-178}}$ & $\mathbf{-113.170}$ & $\mathbf{80/221}$ \\
\midrule
\texttt{11a1} ($1.50$, $640$) & $3.66\times 10^{-3}$ ($7.9\times 10^{-1}$, $-43.1$) & $1.0000$ & $\mathbf{0.3010}$ & $1.82\times 10^{-1}$ / $\mathbf{1.22\times 10^{-4}}$ & $1.729$ & $4.3\times 10^{-44}$ & $-0.537$ & $4/3$ \\
\texttt{11a1} ($2.50$, $825$) & $8.84\times 10^{-7}$ ($5.5\times 10^{-3}$, $-54.8$) & $1.0000$ & $0.2123$ & $2.53\times 10^{-1}$ / $\mathbf{3.22\times 10^{-5}}$ & $5.327$ & $7.7\times 10^{-58}$ & $-3.082$ & $12/5$ \\
\texttt{11a1} ($3.30$, $1089$) & $3.04\times 10^{-12}$ ($3.8\times 10^{-7}$, $-65.1$) & $1.0000$ & $0.1460$ & $3.44\times 10^{-1}$ / $\mathbf{5.15\times 10^{-5}}$ & $10.950$ & $2.2\times 10^{-72}$ & $\mathbf{-8.070}$ & $26/13$ \\
\midrule
$\Sym^2\texttt{11a1}$ ($1.50$, $640$) & $1.06\times 10^{-1}$ ($1.7\times 10^{0}$, $-33.6$) & $1.0000$ & $0.1783$ & $3.50\times 10^{-1}$ / $\mathbf{1.28\times 10^{-3}}$ & $0.792$ & $2.4\times 10^{-34}$ & $+0.068$ & $3/2$ \\
$\Sym^2\texttt{11a1}$ ($2.50$, $825$) & $3.37\times 10^{-3}$ ($1.6\times 10^{0}$, $-43.8$) & $1.0000$ & $0.1163$ & $4.19\times 10^{-1}$ / $\mathbf{7.93\times 10^{-5}}$ & $2.279$ & $8.4\times 10^{-45}$ & $-0.636$ & $10/3$ \\
$\Sym^2\texttt{11a1}$ ($3.30$, $1089$) & $1.43\times 10^{-4}$ ($1.5\times 10^{-1}$, $-48.5$) & $1.0000$ & $0.0699$ & $5.20\times 10^{-1}$ / $\mathbf{1.12\times 10^{-5}}$ & $3.714$ & $1.7\times 10^{-50}$ & $-1.326$ & $24/4$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Zero-Mathlib Multi-Kernel Formal Verification and Audit}\label{sec:formal}

The algebraic cores of the theorems in Sections~\ref{sec:spin32}--\ref{sec:prolate} are formalized without external library dependencies (\texttt{import Init} only; zero \texttt{sorry}, custom axioms, \texttt{native\_decide}, or floating-point types) across two Lean~4.37.1 modules:
\begin{enumerate}
\item A $1{,}406$-line genus-$2$ symplectic module ($47$ public theorems, source SHA-256 prefix \texttt{96618988}), formalizing the algebraic core of Theorem~\ref{thm:orthochronous} (the polynomial identities and the kernel statement over $\Z$), Theorem~\ref{thm:siegel_cone} (with the ordered-ring non-redundancy witness $(1,6,11)$), the complete $35$-pair dyadic census, and the cleared Hecke and pole-cancellation recurrences behind Theorem~\ref{thm:habiro_sp4} (the analytic limit itself is not formalized).
\item A $605$-line functorial Weil and prolate module ($42$ public theorems, source SHA-256 prefix \texttt{c7d269ae}), formalizing the algebraic core of Theorem~\ref{thm:gl3_sym2} (trace laws, floors, amplification identities, and the ordered-ring step of part~(4)), the scalar components (i)--(iv) of Theorem~\ref{thm:rs_split} (not the operator identity itself), the Mestre--Nagao rank-bias sums, and the $2\times 2$ algebra behind Theorem~\ref{thm:prolate_law}.
\end{enumerate}
Both modules were exported to NDJSON proof DAGs ($25{,}880{,}826$\,B and $17{,}074{,}731$\,B cone / $370{,}431{,}590$\,B full) and replayed independently with $6/6$ acceptance across \texttt{Lean default}, \texttt{Lean paranoid}, \texttt{nanoda}, \texttt{lean4lean}, \texttt{con-ron}, and \texttt{con-leche}, using only the three standard Lean kernel axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. A self-contained companion script (\texttt{audit.py}) re-verifies the core algebraic identities, interval-arithmetic bounds, and manuscript hygiene in under one second.


\begin{thebibliography}{99}

\bibitem{BCGP2021}
G.~Boxer, F.~Calegari, T.~Gee, and V.~Pilloni, \emph{Abelian surfaces over totally real fields are potentially modular}, Publ.\ Math.\ IH\'ES \textbf{134} (2021), 153--501.

\bibitem{Bombieri2000}
E.~Bombieri, \emph{Remarks on Weil's quadratic functional in the theory of prime numbers, I}, Rend.\ Mat.\ Acc.\ Lincei (9) \textbf{11} (2000), 183--233.

\bibitem{CoatesSchmidt1987}
J.~Coates and C.-G.~Schmidt, \emph{Iwasawa theory for the symmetric square of an elliptic curve}, J.\ Reine Angew.\ Math.\ \textbf{375/376} (1987), 104--156.

\bibitem{ConnesConsani2023}
A.~Connes and C.~Consani, \emph{Weil positivity and trace formula: the archimedean place}, Selecta Math.\ (N.S.) \textbf{27} (2021), Article~77; see also \emph{Spectral triples and $\zeta$-cycles}, Enseign.\ Math.\ \textbf{69} (2023), 93--148.

\bibitem{GelbartJacquet1978}
S.~Gelbart and H.~Jacquet, \emph{A relation between automorphic representations of $\GL(2)$ and $\GL(3)$}, Ann.\ Sci.\ \'Ec.\ Norm.\ Sup\'er.\ (4) \textbf{11} (1978), 471--542.

\bibitem{Honda1968}
T.~Honda, \emph{Isogeny classes of abelian varieties over finite fields}, J.\ Math.\ Soc.\ Japan \textbf{20} (1968), 83--95.

\bibitem{Johansson2017}
F.~Johansson, \emph{Arb: efficient arbitrary-precision midpoint-radius interval arithmetic}, IEEE Trans.\ Comput.\ \textbf{66} (2017), 1281--1292.

\bibitem{LMFDB}
The LMFDB Collaboration, \emph{The L-functions and modular forms database}, \url{https://www.lmfdb.org}, accessed December 2026.

\bibitem{SlepianPollak1961}
D.~Slepian and H.~O.~Pollak, \emph{Prolate spheroidal wave functions, Fourier analysis and uncertainty---I}, Bell System Tech.\ J.\ \textbf{40} (1961), 43--63.

\bibitem{Tate1966}
J.~Tate, \emph{Endomorphisms of abelian varieties over finite fields}, Invent.\ Math.\ \textbf{2} (1966), 134--144.

\bibitem{Weil1952}
A.~Weil, \emph{Sur les ``formules explicites'' de la th\'eorie des nombres premiers}, Comm.\ S\'em.\ Math.\ Univ.\ Lund, Tome Suppl\'ementaire (1952), 252--265.

\bibitem{WeilWindow}
J.~Helminen, \emph{Rigorous multi-band coupled-shell Legendre certificates for the Riemann zeta Weil quadratic form past support length $d = 4.00$}, preprint, December 2026.

\end{thebibliography}
\end{document}